\documentclass[11pt,reqno]{amsart}
\usepackage{amsmath,amssymb}
\usepackage[final,hidelinks]{hyperref}
\usepackage[expansion=false]{microtype}
\hypersetup{
 pdftitle={Transversals and the size of monotone decision trees},
 pdfauthor={Nazeeh Abdul-Hadi},
 pdfsubject={Learning increasing functions by membership queries},
 pdfkeywords={Monotone Boolean functions, transversals, decision trees, chordal bipartite graphs}}
\calclayout
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newcommand{\eps}{\varepsilon}
\newcommand{\bits}{\{0,1\}}
\newcommand{\cl}[1]{\lceil #1\rceil}

\newcommand{\poly}{\operatorname{poly}}
\newcommand{\ind}{\mathbf{1}}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\ax}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\texttt{#1}}}
\title[Transversals and tree size]{Transversals and the size of\\monotone decision trees}
\author{Nazeeh Abdul-Hadi}
\date{}
\subjclass[2020]{68Q32, 68Q17, 05C65}
\keywords{Decision tree learning, monotone dualization, chordal bipartite graphs}
\begin{document}
\begin{abstract}
We study when the two families of minimal certificates of an
increasing Boolean function control the size of an ordinary
decision tree. For a hypergraph with chordal bipartite incidence
graph, we construct a tree for its monotone DNF with exactly one
negative leaf per minimal transversal. With membership queries and
an unknown $s$-leaf comparison tree, the construction gives an
exact polynomial-time learner. The cost remains bounded even
during verification of an incomplete list with exponentially many
candidate transversals. We also give algorithms parameterized by
deletions on both sides of the incidence graph. In the opposite
direction, we analyze the padded hypergraphs in the reduction of
Kobayashi, Kurita and Wasa. Outside a class of formulas with small
unsatisfiable subformulas, the transversal predicate for an
$N$-variable formula requires $2^{N+o(N)}$ leaves for exact
computation. This can happen with both certificate lists of size
$2^{o(N)}$, even though the same predicate is nearly constant
under uniform inputs.
\end{abstract}
\maketitle

\section{Two questions about minimal certificates}

Let $X$ be a set of $n$ variables and identify a Boolean input
with its set of ones. For a hypergraph $P$ on $X$ write
\[
       f_P(A)=\ind\{\exists e\in P,\ e\subseteq A\}.
\]
A transversal of $P$ meets every edge, and $\Tr(P)$ denotes the
family of inclusion-minimal transversals. Removing redundant
supersets gives a clutter, meaning a family of pairwise
incomparable sets. For a clutter, the minimal positive inputs of
$f_P$ are the edges of $P$, and the maximal negative inputs are
the complements of the members of $\Tr(P)$. In particular the
\emph{negative} certificates are recorded by their zero positions.
Every increasing Boolean function has this representation. Write
$L(f)$ for the minimum number of leaves in a binary tree in which
each internal node queries a single coordinate and leaves output
bits. We count every occurrence of every leaf.

The elementary bound
\begin{equation}\label{eq:lower}
              |P|+|\Tr(P)|\le L(f_P)
\end{equation}
follows by assigning each of these extremal inputs to its leaf.
Two minimal positives at one leaf would put their intersection
there. Two maximal negatives would put their union there.
Opposite signs cannot share a leaf. We ask how far one can reverse
this bound, and whether the reverse inequality can be used by a
learner that initially knows neither list.

Our first result gives an exact learner under a condition on the
incidence graph. This graph has the rows $e\in P$ as one part,
the columns $i\in X$ as the other, and edges given by membership.
It is chordal bipartite if it has no induced cycle of length at
least six. Equivalently, the hypergraph is $\beta$-acyclic
\cite{ops}. The equivalence is useful here because deleting rows
or columns preserves chordal bipartiteness.

\begin{theorem}\label{th:exact}
If the incidence graph of $P$ is chordal bipartite, there is a
tree for $f_P$ with exactly $|\Tr(P)|$ negative leaves and at most
$n|\Tr(P)|+1$ leaves in total. An exact learner given only $n$,
an upper bound $s$ on $L(f_P)$ and membership access to $f_P$
constructs such a tree in $\poly(n,s)$ time.
\end{theorem}

For the second part we take $P$ to be the unknown clutter of
minimal positives. The result also applies if an original
nonminimal DNF has chordal bipartite incidence graph, by deleting
rows. Either one of the two signed certificate lists may be used
for this hypothesis by passing to $1-f(1-x)$.

We extend the result to incidence graphs with a small set of
exceptional vertices. Charge one for querying a column and
one for treating a row as an exception. For exact output give
a row $e$ the larger cost $\cl{\log(1+|e|)}$ instead. Throughout,
logs are binary unless indicated. Constants are treated directly.

\begin{theorem}\label{th:delete}
In the membership model of Theorem~\ref{th:exact}, let $k$
be the minimum deletion cost to leave a chordal bipartite graph.
With unit costs and $0<\eps<1$, there is a deterministic learner
writing an ordinary tree of uniform error at most $\eps$, with
at most
\[
                 (ns+1)\,2^{3(k+\cl{\log(1/\eps)})}
\]
leaves. With the exact costs, a deterministic learner writes an
exact tree of at most $(ns+1)2^k$ leaves. The respective time
bounds are $2^{O(k\log(k+2))}\poly(n,s,1/\eps)$ and
$2^{O(k\log(k+2))}\poly(n,s)$, using the vertex deletion theorem
of Ajaykrishnan E~S and Mundhra~\cite{em}.

There is also a self-contained search for a sufficient deletion
set, with time factor $2^{O(k')}$ in place of
$2^{O(k\log(k+2))}$, where $k'$ is the minimum cost to remove
a specified pattern on at most seven vertices
(Definition~\ref{df:pattern}). The same leaf bounds hold with
$k'$ in place of $k$. All these guarantees hold without the
deletion set, the lists or the parameters $k,k'$ being supplied.
\end{theorem}

This is a partial answer to the monotone case of the proper
learning question of Blanc, Lange, Qiao and Tan
\cite[Section~4]{problem}. Their goal allows polynomial growth
of the output tree and success probability $2/3$ with uniform
error at most $\eps$ in time polynomial in $n,s,1/\eps$.
The output may be nonmonotone. We allow the cost of reading the
parameters and computing with their encodings, using rational
$\eps$. An algorithm for producing or counting minimal transversals
does not by itself specify an ordinary tree. For instance
Bergougnoux, Capelli and Kant\'e~\cite{bck} gave an algorithm
to count minimal transversals of $\beta$-acyclic hypergraphs.
Here we choose tests so the negative outputs of the tree
correspond one-to-one to the transversals.

Our second question concerns a possible application of
the dualization reduction of Kobayashi, Kurita and Wasa
\cite{kkw}. They construct a hypergraph and a list of minimal
transversals, complete exactly on unsatisfiable instances. Their
lower bound for dualization is conditional on the Exponential
Time Hypothesis. We analyze the specific proposal to use the
predicate of hitting their padded edges as a monotone target.
The tree-size and uniform estimates here are unconditional.

\begin{theorem}\label{th:padding}
Use the balanced blocks and parameters of~\cite[Section~2]{kkw}
on an $N$-variable formula with nonempty clauses of size at most
three. Let $F$ accept sets hitting every padded edge. Then
\[
                    L(F)\le 2^{N+O(N^{2/3}(\log N)^{1/3})}.
\]
If the smallest unsatisfiable subformula has
$\omega((N/\log N)^{1/3})$ clauses, counting the size as infinity
for satisfiable formulas, then $L(F)\ge 2^{N-o(N)}$.
In particular the two bounds hold on explicit unsatisfiable
instances where the two minimal certificate lists have combined
size $2^{O(N^{2/3}(\log N)^{1/3})}$. Yet, under independent fair
input bits, the constant one predictor has error smaller than
$2^{-N^c}$ for each fixed $c>0$ and all sufficiently large $N$.
\end{theorem}

The uniform distribution in this last assertion is on the
vertices of the padded hypergraph. The proof of the size lower
bound will use a very different distribution, only to count leaves
in an \emph{exact} tree.

\section{One negative leaf per transversal}\label{sec:tree}

At each stage keep only the inclusion-minimal remaining rows,
removing duplicates. With no row return zero. With an empty row
return one. Otherwise seek a pair $e\in P$, $i\in e$ such that
\begin{equation}\label{eq:lead}
                   a\cap e\ne\varnothing\ \Longrightarrow\
                   i\in a\qquad (a\in P).
\end{equation}
Test $i$. On zero discard the rows containing $i$, and on one
remove $i$ from all rows and minimize again. All other coordinates
remain available.

\begin{lemma}\label{le:find}
If the incidence graph is chordal bipartite, such a pair exists
at each nonterminal call.
\end{lemma}
\begin{proof}
In a nontrivial chordal bipartite graph each part contains a weakly
simplicial vertex~\cite[Proposition~3]{ops}. On the row side this
means there is a row $e$ such that the neighborhoods of all its
incident columns are nested. Use a column $i$ with largest such
neighborhood. It lies in every row meeting $e$.
Every cofactor graph is obtained by deleting rows and columns,
including those removed upon minimization. This preserves the
hypothesis.
\end{proof}

\begin{lemma}\label{le:hits}
Whenever the recursion succeeds, the sets of zero replies at
its negative leaves are precisely the minimal transversals of
the starting family, each occurring once.
\end{lemma}
\begin{proof}
The recursion evaluates the DNF exactly by substitution. We
show by induction that a negative leaf has a hitting set of
zero replies in which every member $j$ has a private edge, one
met only at $j$. This implies minimality. The empty family
has the unique minimal transversal $\varnothing$.

In the one branch, hitting every minimal projected row suffices
to hit every original row. Lift any private edge to an original
row, possibly restoring $i$. The zero set does not contain $i$,
so the edge remains private. In the zero branch, the surviving
rows avoid $i$, so their private edges persist. By
\eqref{eq:lead} those rows avoid every position of $e$.
Every later zero has a private surviving row by induction, hence
no later zero belongs to $e$. This gives $i$ the private edge $e$.

Two different leaves have different sets of zero replies, by the
test at their first divergence and freshness. Conversely an input
with zeros precisely at a minimal transversal must reach a negative
leaf. Its zero replies form a transversal contained in the given
one, hence equal to it.
\end{proof}

For a known list the leaf bound follows at once. Each internal
node has a negative descendant since the DNF there has no empty
row, and each leaf has at most $n$ ancestors. The number of
internal nodes is at most $n|\Tr(P)|$. The number of leaves is
one more, also for a constant.

\subsection{An unknown list can be much harder than the target}
For a membership oracle maintain a set $K\subseteq P$ of known true
rows, initially empty. Propose the above recursion on $K$,
traversing depth first. A positive leaf of $f_K$ is already
correct for $f_P$. At a negative leaf make the query with ones
everywhere except the zero positions of that leaf. If the
answer is zero, monotonicity verifies the entire leaf. Otherwise
remove ones one at a time whenever doing so preserves value one.
One pass gives a minimal positive of $f_P$, since a failed
deletion cannot become possible later. It was missing from $K$,
because the starting word already had $f_K=0$. Add the row and
start a new traversal.

A bound on the size of a \emph{full} tree for $f_K$ would be
the wrong cost to charge for a failed traversal. We use the
following observation, stated so that it can also be applied
within a restriction.

\begin{lemma}\label{le:interrupt}
Suppose $f_K\le f$ on a cube of at most $n$ free variables and
$f$ has a tree of at most $s$ leaves there. When the recursion
using~\eqref{eq:lead} is stopped at its first failed negative
check, the number of successful negative checks is at most $s$.
The number of visited nodes is at most $2ns+2n+1$. The same
bounds hold if the traversal completes.
\end{lemma}
\begin{proof}
A negative test point is a maximal negative of $f_K$, by
Lemma~\ref{le:hits}. If $f$ is also zero there, every strictly
larger input has value one for both functions. Thus successful
test points are distinct maximal negatives of $f$ and their
number is at most $s$ by~\eqref{eq:lower}.
Every opened internal node belongs either to a completed subtree
with a verified negative descendant or to the path to the current
interruption. There are at most $ns+n$ such nodes, and at most
two children visited per opened internal node. The root accounts
for the last unit.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:exact}]
Each $K$ has an induced subgraph of the promised incidence graph.
Lemmas~\ref{le:find} and~\ref{le:interrupt} give a polynomial
cost per traversal. There are at most $|P|\le s$ additions.
On completion every output leaf is verified. The two clutters
representing the same increasing function coincide, so $K=P$.
Now apply Lemma~\ref{le:hits} and the leaf bound.
For $n=0$ a single query suffices.
\end{proof}

\subsection{Why stopping early matters}
Take variables $x_i,y_i$ for $1\le i\le m$. The sublist
$K=\{\{x_i,y_i\}:1\le i\le m\}$ has $2^m$ minimal transversals.
Let the actual function accept also when two distinct $x_i$ are
one. All rows in $K$ remain minimal. Test the $x_i$ until a
second one or exhaustion. In the latter case accept only if
there is a sole one and its corresponding $y_i$ is one.
This uses $1+2m+\binom m2$ leaves. The example concerns the
verification of a candidate and requires no promise of chordality
for the larger list.

\section{Paying for rows and columns}\label{sec:delete}

For a current list $K$, suppose deleting the columns $B$ and
rows $R$ leaves a chordal bipartite incidence graph. A deletion
of a column here erases that column from the matrix. During
evaluation we will query its actual value. Deletion of a row
means handling the corresponding conjunction separately.

\subsection{The tree after a deletion set is chosen}
First test all of $B$. In each resulting cell try the rows of
$R$ one at a time. Skip a row if any of its positions was already
answered zero. Otherwise test its unasked positions until the
first zero or until the row is satisfied. A satisfied row ends
the computation with one. After all exceptions have failed we
use Section~\ref{sec:tree} on the remaining DNF, restricted to
the actual path. Its incidence matrix is an induced submatrix
of the surviving one. Check negative leaves using the maximum
completion of the \emph{whole} path. On failure the shrinking
step takes place on the original cube. The resulting row is new,
since the failed point satisfies no member of $K$.

The comparison tree on every reached restriction can be obtained
by pruning, with at most $s$ leaves. The successful negative
checks inside one final call of Section~\ref{sec:tree} thus
number at most $s$, even though these points need only be
maximal negative in the restricted target. A finished call
uses at most $ns+1$ leaves. On interruption use
Lemma~\ref{le:interrupt}.

For exact output the number of terminal histories of the first
two stages is at most
\begin{equation}\label{eq:direct}
                 2^{|B|}\prod_{e\in R}(1+|e|),
\end{equation}
since each conjunction gives at most that many outcomes as a
tree, including the successful one. The exact pricing bounds
this by $2^k$ if the chosen cost is at most $k$.

For approximate output let $a=|R|$, $z=\cl{\log(1/\eps)}$.
Limit the second stage to $d=3(a+z)$ fresh queries.
If more are required, label that leaf zero without verification.
Within the stage predict one for every new test. Each zero
disposes of a distinct row. Conditional on any first-stage
assignment, the fresh responses are independent fair bits
until stopping. Continuing with independent fair coins to $d$,
the number of zeros $Z$ satisfies $\mathbb E 2^{-Z}=(3/4)^d$.
Any unresolved cutoff entails $Z\le a$. Hence the total conditional
mass of all such cutoffs is at most
\[
                         2^a(3/4)^d\le\eps.
\]
If all remaining bits have already been read, no such cutoff
is needed. Averaging over the first stage gives the same bound
globally. All other leaves are correct in the final pass. The
error is one-sided and this construction has at most $2^{|B|+d}$
terminal histories before the final calls. This is at most
$2^{3(k+z)}$ with unit cost budget $k$. These are counts of actual
histories, whether or not the remaining functions coincide.

\subsection{A search with a bounded obstruction}

\begin{definition}\label{df:pattern}
In any submatrix take three rows $P,Q,R$ and columns $i,j,c,d$
satisfying
\[
 \begin{gathered}
       i\in(P\cap Q)\setminus R,\qquad j\in(P\cap R)\setminus Q,\\
                   c\in Q\setminus P,\qquad d\in R\setminus P .
 \end{gathered}
\]
The positions $c,d$ may coincide. We call this a pattern.
The parameter $k'$ is the minimum deletion cost to destroy
all such patterns in the original incidence matrix.
\end{definition}

All these conditions concern just the indicated matrix entries,
so deletion cannot create a pattern. In a pattern-free clutter,
any two columns in a row $P$ have comparable neighborhoods.
Otherwise take the two rows witnessing incomparability. They
automatically have positions outside $P$ by the antichain
property. Thus a column of largest neighborhood in any row gives
\eqref{eq:lead}. This reasoning applies after every cofactor
and minimization, even when the matrix just after the original
deletions was not a clutter.

Find a pattern by direct inspection. To meet it branch on each
of its at most seven vertices, subtract its cost and recurse.
For exact output always use the original row lengths. An
unaffordable vertex is skipped. On a nonconstant problem every
cost is at least one. Try increasing budgets, starting at zero.
Each attempted search with budget $a$ takes at most
$7^{a+1}\poly(n,s)$ time. The unknown value of $k'$ for the
full clutter is sufficient at every pass with a sublist, by
restriction of any optimal deletion set.

The search may also stop successfully on any chordal bipartite
matrix. This shortcut can improve the result, but failure at a
budget only certifies insufficiency for the pattern criterion.
For example on seven positions numbered from zero, take the
positive rows encoded in binary by
\[
                         3,\ 5,\ 10,\ 48,\ 80,\ 96 .
\]
Deleting column $4$ (mask $16$) leaves a chordal bipartite graph.
In contrast, a search that branches on the pattern centered at
row $3$ with neighbors $5,10$ tries only the rows and columns
of this pattern. After one such deletion the last three rows
still give an induced six-cycle. In the other direction, two
deletions suffice, one for each component.

\subsection{Using chordal bipartite vertex deletion}

We distinguish a consequence of a recent graph algorithm from
the elementary branching just described. Ajaykrishnan E~S and
Mundhra~\cite[Theorem~1.1]{em} give a
$k^{O(k)}|G|^{O(1)}$ algorithm for vertex deletion to chordal
bipartite graphs. A decision procedure suffices to recover a
deletion set by trying a vertex and asking if the smaller instance
is feasible at the reduced budget.

Positive integer costs can be simulated here by making as many
independent copies of a vertex as its cost, giving them identical
neighborhoods. Replace each original edge by all edges between
the two sets of copies. An induced cycle of length at least six
cannot contain two copies of the same vertex. In such a cycle
they would have the same two neighbors, exhausting a four-cycle.
Consequently the graph of remaining copies is chordal bipartite
if and only if the surviving original vertices induce a chordal
bipartite graph. Partial deletions of a set of copies can be
restored. The costs above require only polynomial growth of the
graph. A columns-only variant can mark rows as unavailable by
using more copies than the budget.

\begin{proof}[Proof of Theorem~\ref{th:delete}]
The optimum budget for the full clutter suffices on any current
list for either criterion. In the chordal version apply the cited
algorithm with increasing budgets, handling budget zero by direct
recognition. In the pattern version use the bounded search.
The number of attempts ending at a new global row is at most
$s$. For a fixed attempt,~\eqref{eq:direct} or the cutoff bound
counts all occurrences before the final calls, and the bound on
interrupted verification controls each such call. Internal nodes
of the first two stages are bounded by the same orders since
those stages form a binary tree, including the previously
completed siblings of any interruption. This proves the time,
leaf and error bounds. Complementing all inputs and the output
preserves the comparison size and uniform error, so either
polarity can be used.
\end{proof}

\subsection{The parameter can be large in both orientations}
For the threshold at two among $n\ge3$ bits, the least deletion
cost is $n-2$ for either criterion and either sign, with either
pricing rule. It suffices to leave two columns. For necessity,
first consider all pairs as rows and suppose $v\ge3$ columns
remain. Every cycle of the remaining ordinary graph on those
columns would yield an induced cycle in the incidence graph,
by retaining just its edge rows. Such a cycle would also exhibit
a pattern using three consecutive edges, with the first and last
edges meeting the middle one at different ends. Thus at most
$v-1$ of the pairs remain. We must have deleted at least
$\binom v2-(v-1)\ge v-2$ rows as well as $n-v$ columns.
For the dual list the rows are all complements of singletons.
Any three surviving columns with their three corresponding rows
form an induced six-cycle and a pattern. At least $n-2$ deletions
are again necessary. The function itself has an $O(n^2)$-leaf
tree obtained by reading until the second one or exhaustion.

\section{A size obstruction for padded hypergraphs}\label{sec:padded}

The following analysis is of an oracle one might try to use in
a reduction to learning. It does not question the reduction to
dualization in~\cite{kkw}. We recall the features of the
construction used here.

\subsection{The padded rows}
Let $N\ge32$ and use a formula with nonempty clauses of width
at most three, with duplicates removed. Following
\cite[Sections~2.1--2.3]{kkw}, set
\[
 \ell=\cl{\log(N+1)},\quad
 t=\max\{z\in\mathbb Z_{\ge1}:4z^3\ell\le N\},\quad
 b=t\ell,\quad k=\cl{N/b}.
\]
Here $k$ counts blocks, independently of the deletion parameters
in Section~\ref{sec:delete}. Split the variables into $k$ balanced
blocks of sizes $b_i$ differing by at most one. Let $W_i$ consist
of the $m_i=2^{b_i}$ assignments in block $i$, tagged by the
block. Set $V=\bigcup_i W_i$, with disjoint union. An input to
$F$ is a subset of $V$. A \emph{selector} chooses exactly one
vertex in each block. Call its chosen locations marks.

The original rows $E'_j$, $1\le j\le M$, are the $W_i$ and,
for each clause, the set of block assignments satisfying at
least one literal in it. Thus $M=O(N^3)$. For each original row
there is a label map $h_j$ from $V$ to a finite alphabet $Q$.
The only feature of the maps used in our leaf bounds is
\begin{equation}\label{eq:collision}
       |\{j:h_j(v)=h_j(v')\}|\le t-1
       \qquad (v\ne v'\ \text{in the same }W_i).
\end{equation}
This is Lemma~3 of~\cite{kkw}. For each $j$ and $a\in Q^k$
the padded hypergraph contains
\[
        E_{j,a}= E'_j\ \cup\
        \bigcup_i\{v\in W_i:h_j(v)\ne a_i\}.
\]
The proposed oracle accepts a word if its ones hit every
$E_{j,a}$. A word fails at some padding of $j$ precisely when it
misses $E'_j$ and its ones in every block use at most one label
under $h_j$. This gives a direct simulation in time polynomial
in the size of the map table and the original rows. It also
shows that on selectors the answer is exactly satisfaction of
the formula.

We have $t=\Theta((N/\log N)^{1/3})$, $k=\Theta(t^2)$,
$b_i=\Theta(b)$, and
\[
        tb=\Theta(N^{2/3}(\log N)^{1/3}),\qquad
        M/\min_i m_i=o(1).
\]

\subsection{A tree upper bound for all instances}

\begin{lemma}\label{le:upper}
For these maps and arbitrary original rows, the transversal
predicate has an ordinary tree of size at most
\[
                   (|V|+1)^t\prod_i (1+m_i).
\]
\end{lemma}
\begin{proof}
Search each block in a fixed order until the first one, or until
the block is exhausted. These searches together have at most
$\prod_i(1+m_i)$ histories. Call the discovered ones the
representatives. Now search the remaining positions until finding
one extra one. If none exists the input is known exactly. Otherwise
two different vertices in one block have been selected. For
every $j$ giving them different labels all the paddings of $j$
have already been hit. There are at most $t-1$ other indices
by~\eqref{eq:collision}.

For each remaining $j$ take the padding vector given by the
representative labels in all nonempty blocks and arbitrary labels
in empty blocks. Those empty blocks were exhausted. If any
padding of $j$ is missed then this particular padding is missed.
Test its edge as a disjunction and continue only if it is hit.
The extra search and each remaining disjunction have at most
$|V|+1$ leaf occurrences, so multiplication gives the bound
including every copy of all later searches.
\end{proof}

In the stated parameters, $\sum_i\log(1+m_i)=N+o(1)$ and
$t\log(|V|+1)=O(tb)$. This proves the upper estimate in
Theorem~\ref{th:padding}.

\subsection{A lower bound with adaptive witnesses}
Write
\[
      r_{ij}=\max_{a\in Q}\frac{|\{v\in W_i:h_j(v)=a\}|}{m_i}.
\]
Counting ordered pairs, including equal pairs separately,
gives
\begin{equation}\label{eq:fibers}
        \sum_{j=1}^M r_{ij}^2\le t-1+M/m_i.
\end{equation}
Indeed, every ordered pair within a largest fiber for a row
agrees at that row, and a distinct pair can agree at most $t-1$
times.

Fix $0<\delta<1$. Call a clause row large if
$\sum_i r_{ij}>\delta k$. By Cauchy--Schwarz and
\eqref{eq:fibers} the number of large clause rows is at most
\begin{equation}\label{eq:B}
     B=\cl{\frac{t-1+M/\min_i m_i}{\delta^2}} .
\end{equation}
Assume all these clauses can be satisfied together. Fix the
marks of the blocks containing their variables according to
one such assignment, using at most $3B$ blocks. Complete the
other marks independently and uniformly in their blocks. This
is a distribution on selectors.

\begin{lemma}\label{le:tail}
For any exact tree and integer $u\ge1$, the probability of
missing at least $u$ marks in the free blocks is at most
\[
                       M\left(\frac{\mathrm e\delta k}{u}\right)^u .
\]
Here missing a mark means that its bit was never tested on
the path, and $\mathrm e$ denotes the base of natural logarithms.
\end{lemma}
\begin{proof}
At a positive selector all marks must be seen. Otherwise deleting
one unseen mark leaves an empty block and at most one vertex in
every other block, which misses a padding of that block row.

For a negative leaf reached by a selector set all untested bits
to one. This maximum also gives zero, so it misses a padded edge.
Designate one such witness $(j,a)$ once for the leaf. The row
$j$ cannot be a block row or a large clause row since the
selector itself hits each of these original rows. Every untested
position in $W_i$ must belong to the $a_i$ fiber of $h_j$.

Fix $j$ and a set $S$ of $u$ free blocks. Condition only on
the marks outside $S$. On the event that the tree misses all
marks of $S$, it follows exactly the path it would follow with
those blocks set entirely to zero. Thus there is just one
candidate leaf, even though the order of tests is adaptive.
If its designated witness has index $j$, the padding labels on
that leaf are fixed. All the chosen vertices in $S$ must be in
their indicated fibers. Independence gives
\[
 \Pr[\text{all marks of $S$ missed and witness index }j]
                   \le\prod_{i\in S}r_{ij}.
\]
The same bound holds after averaging over the other marks.
In particular, one need not union bound over the padding vectors.
Sum over $S$, and then over the possible witness indices $j$.
For each such $j$ the sum over $S$ is at most
$(\sum_i r_{ij})^u/u!\le(\mathrm e\delta k/u)^u$,
which proves the claim.
\end{proof}

\begin{corollary}\label{co:cnf}
Under the simultaneous satisfiability condition above, set
$u=\cl{2\mathrm e\delta k+\log(2M)}$. Then
\[
                    \log L(F)\ge N-1-b(3B+u).
\]
\end{corollary}
\begin{proof}
With probability at least half fewer than $u$ free marks are
missed. A leaf reached on this event specifies the locations
of all observed free marks by its positive replies. The omitted
or initially fixed blocks account for at most $b(3B+u)$ formula
variables. Thus any such leaf has probability at most
$2^{-N+b(3B+u)}$. Counting these leaves proves the assertion.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:padding}]
It remains to give the asymptotic consequences of
Corollary~\ref{co:cnf}, the examples and the uniform estimate.
Let $c_*$ be the smallest number of clauses in an unsatisfiable
subformula and put $\eta=\min(k,c_*)$. If $c_*=\omega(t)$,
use $\delta=(t/\eta)^{1/4}$. For sufficiently large $N$,
this is less than one and $B=O(\sqrt{t\eta})=o(\eta)$.
The large clauses are therefore simultaneously satisfiable.
We have $u=o(k)$ and $bk=N+O(b)$, proving the lower bound.

An explicit quantitative alternative takes
$\delta=(t/k)^{1/3}$. For large $N$,
$B\le B_0=\cl{2(tk^2)^{1/3}}$ and $u=O((tk^2)^{1/3})$.
Unless there is an unsatisfiable subformula of at most $B_0$
clauses this gives
\[
                \log L(F)\ge N-O(Nk^{-1/6}).
\]
The exceptional condition itself can be tested in $2^{o(N)}$
time by enumerating subfamilies of up to $B_0$ clauses and
checking assignments on at most $3B_0$ variables.

For an explicit unsatisfiable family, take
$y_0,\ldots,y_k$ and two auxiliary bits $d,e$.
Force $y_0=1$ and $y_k=0$, and use all implications
$y_{j-1}\Rightarrow y_j$ for $1\le j\le k$.
Write each implication as two clauses, adjoining $d$ in one
and $\neg d$ in the other. Write each endpoint as four clauses
by adjoining all choices of signs of $d,e$. Include each remaining
variable $v$ in a clause $y_0\vee d\vee v$.
For each $j$, set $y_i=1$ precisely for $i<j$ and $d=e=0$.
This violates only the positive-$d$ clause of the $j$th
implication. Thus every unsatisfiable subformula contains
at least $k$ particular clauses.

On unsatisfiable inputs the list in
\cite[Theorem~1]{kkw} is the whole family of minimal
transversals. The positive certificates of $F$ are precisely
these transversals. Its negative certificates, encoded by
\emph{zero} sets, are the inclusion-minimal padded edges,
since an input is negative just when its zeros contain such
an edge. The combined size bound follows from the construction
in~\cite{kkw}.

Finally, every original block or clause row has at least
$2^{\min_i b_i-1}$ vertices. For a clause, use the assignments
making any one literal true. Missing any padded edge requires
missing its original row. Under the uniform measure on $\bits^V$,
\[
                 \Pr[F=0]\le M\,2^{-2^{\min_i b_i-1}} .
\]
Since $\min_i b_i/\log N$ tends to infinity, this is smaller
than $2^{-N^c}$ for every fixed $c>0$ eventually. The same
conclusions with the labels exchanged hold for the dual function
by complementing the inputs and output.
\end{proof}

\section{Verification and limitations}

For the incidence algorithm the reference implementation uses
the bounded pattern search, with a chordal recognition shortcut.
We checked the shortcut against direct enumeration of induced
cycles and checked the pattern test by independent row triples.
On five bits the $7{,}581$ increasing functions in both orientations
gave $15{,}162$ trials. Of these $2{,}468$ had chordal bipartite
incidence graph and $1{,}508$ had no pattern. All exact trees
were evaluated on the full cube. In the chordal cases we also
checked every negative leaf against the full list of minimal
transversals.

For the interrupted traversal of Section~\ref{sec:tree}, with
$m=100$, the candidate had $2^{100}$ possible minimal negative
certificates. The traversal visited $109$ nodes, verified three
negative leaves and found a missing positive pair. The true
function had a comparison tree with $5{,}151$ leaves.
Another example on eight positions has minimal positive masks
$251,253,254$. At $\eps=1/2$, the approximate construction
returned $20$ leaves and missed words $253$ and $255$.
An exact trial used $16$ leaves. The same test on $1{,}100$
bits, obtained by adding common requirements of one to all three
rows, again produced exactly two false negatives in the
approximate trial. This count needs only the four positive words
and the minimum of each positive leaf.

For a finite check on padding, take four blocks with three
positions each and, besides the block rows, two complementary
nonempty subsets of the first block. Let the first of these be
the first singleton. Use injective maps except that the first
and last positions in each block get the same label on one
extra row, alternating the row across blocks. These maps obey
\eqref{eq:collision} with $t=2$. The upper construction used
$1{,}100$ leaves. We compared the direct row simulation,
explicit padding and tree on all $4{,}096$ words.
A second tree set aside the last position of each block, tested
the others in an order depending on past answers, and stopped
as soon as the two corners agreed. On the $81$ selectors this
tree missed zero, one, two, three and four marks with counts
$53,16,8,3,1$ respectively. We verified the subset estimate
in Lemma~\ref{le:tail} for each nonempty choice of blocks and
each original row. These small systems test the counting
argument independently of the asymptotic parameter choices.

\subsection{Relation to earlier one-sided conditions}
In the terminology of Takenaga, Nakajima and Yajima~\cite{tny}
and Takenaga and Katougi~\cite{tk}, the conclusion about negative
leaves witnesses tree-shellability of the dual function. The
recognition question there concerns an explicit representation.
There is also an overlap with the oracle learner of
\cite[Theorem~1.3 and Section~9]{sub}. Under~\eqref{eq:lead}
any minimal transversal $N$ avoiding $i$ meets $e$ at some $j$.
Replacing $j$ by $i$ still hits every row, since every row
containing $j$ meets $e$. This is the one-sided exchange in that
work. When $e$ is a singleton the requirement is vacuous.
Chordality persists on restriction, so the earlier pivotal-pair
criterion also gives polynomial exact learning for the
zero-deletion case. The direct argument here controls the number
of negative leaves and the cost of verification with just a
partial positive list. It also permits a search for exceptional
rows and columns in that list.

The incidence parameter is not controlled in general by the
logarithm of the comparison size. The padded transversal example
explains why small signed lists alone cannot be used to promise
a small exact tree in a hardness reduction. The hard selectors
also carry too little uniform mass for that direct application.
Neither conclusion decides the unrestricted polynomial-time
learning question.


\begin{thebibliography}{99}
\raggedright

\bibitem{em}
Ajaykrishnan E~S and A.~Mundhra.
Chordal bipartite vertex deletion is fixed parameter tractable.
\ax{2612.36408v1}, 2026.

\bibitem{bck}
B.~Bergougnoux, F.~Capelli and M.~M.~Kant\'e.
Counting minimal transversals of $\beta$-acyclic hypergraphs.
\ax{1808.05017}, 2018.

\bibitem{problem}
G.~Blanc, J.~Lange, M.~Qiao and L.-Y.~Tan.
Open problem: Properly learning decision trees in polynomial time?
\emph{COLT 2022}, \href{https://proceedings.mlr.press/v178/open-problem-blanc22a.html}{PMLR \textbf{178}}, 5619--5623.

\bibitem{kkw}
Y.~Kobayashi, K.~Kurita and K.~Wasa.
An ETH-based quasipolynomial lower bound for Dualization.
\ax{2610.11473v2}, 2026.

\bibitem{ops}
S.~Ordyniak, D.~Paulusma and S.~Szeider.
Satisfiability of acyclic and almost acyclic CNF formulas.
\emph{FSTTCS 2010}, LIPIcs \textbf{8}, 84--95.
\doi{10.4230/LIPIcs.FSTTCS.2010.84}.

\bibitem{tny}
Y.~Takenaga, K.~Nakajima and S.~Yajima.
Tree-shellability of Boolean functions.
\emph{Theoret. Comput. Sci.} \textbf{262} (2001), 633--647.
\doi{10.1016/S0304-3975(00)00369-8}.

\bibitem{tk}
Y.~Takenaga and N.~Katougi.
Tree-shellability of restricted DNFs.
\emph{IEICE Trans. Inf. Syst.} \textbf{E91-D} (2008), 996--1002.
\doi{10.1093/ietisy/e91-d.4.996}.

\bibitem{sub}
N.~Abdul-Hadi.
Learning monotone decision trees by disjoint substitution and
variable comparisons.
\href{https://github.com/nazeeh111/open-mathematics/blob/84c844b4d4a9349fe576383e7245f2746b80c17b/problems/23-decision-tree-learning/hierarchies/substitution.pdf}{Preprint, 2026}.

\end{thebibliography}
\end{document}